\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}

\newcommand{\ind}{\mathbf 1}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\eps}{\varepsilon}
\newcommand{\av}{\mathop{\mathrm{avg}}}
\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathbb N}

\newcommand{\ch}{\operatorname{ch}}
\title[Non-power counterexamples and nonconstructive existence]{Beyond the Halo Conjecture: Non-Power Counterexamples and Nonconstructive Existence}
\author{Fengyou Sun}
\date{December 17, 2026}
\subjclass[2020]{Primary 42B25; Secondary 28A15, 42B35, 46E30}
\keywords{Halo conjecture, differentiation basis, restricted weak type, critical tensorization, tree capacity, Baire category}
\begin{document}
\begin{abstract}
For $p>2$ and $k\ge1$ we construct a homothecy-invariant Busemann--Feller density basis in $\R^k$ with indicator halo comparable to $t^p(1+\log t)^{p(k-1)}$. A compactly supported function in the corresponding integrability class has infinite upper shrinking averages almost everywhere on the unit cube. The logarithmic exponent comes from independent products of one-dimensional bases with a common critical exponent. We obtain the one-dimensional estimates by testing pairs of cells on successively finer grids and bounding a second moment on each band. The finite estimates also give a probabilistic existence proof and residual divergence in the positive cone. One witness works for every infinite subselection in each coordinate. The product argument applies for all $p>1$ under explicit one-dimensional hypotheses, which also follow from the restricted weak-type estimate claimed for Goel's line templates.
\end{abstract}
\maketitle

\section{Introduction}
A differentiation basis recovers the value of a function at a point by averaging over sets that contain the point and shrink to it. For an indicator $\ind_E$, the average on a set $R$ is simply the fraction of $R$ occupied by $E$. Fix a threshold $\alpha\in(0,1)$ and take the union of all regions on which this fraction exceeds $\alpha$. This union is the halo of $E$ at level $\alpha$. Its size measures how far a set of prescribed volume can influence the averages seen from other points. The Halo Conjecture of de Guzm\'an asks whether the growth of this amplification as $\alpha$ decreases determines a class of unbounded functions that the basis must differentiate \cite{deguzman,hagelstein}.

The difficulty is that a single region can collect substantial contributions from many levels of a function. For $f\ge0$, layer cake gives
\[
 \av_R f=\int_0^\infty \frac{|R\cap\{f>s\}|}{|R|}\,ds .
\]
An indicator estimate controls the exceptional points for each level separately. To understand their combined effect one must also know how often the \emph{same} region gives large contributions across levels. In our examples the fraction of a region in the $a$th band decays geometrically, while the function on that band grows at the reciprocal rate. Each band then contributes a comparable amount to the average. The question is whether this accumulation survives the integrability requirement imposed by the basis's own halo.

\subsection*{The native differentiation problem}
Let $\B$ be a nonempty family of bounded nonempty open sets in $\R^k$, closed under translations and positive scalar dilations. The Busemann--Feller convention allows every $x\in R$ to use $R$. For locally integrable $f$ set
\[
 \av_R f=\frac1{|R|}\int_R f(y)\,dy,\qquad
 M_\B f(x)=\sup_{x\in R\in\B}\av_R |f|.
\]
The basis differentiates $f$ if $\av_R f\to f(x)$ for almost every $x$ as $x\in R\in\B$ and $\diam R\to0$. It is a density basis if it differentiates every indicator. For $0<\alpha<1$ and $t\ge0$ define
\[
 C_\B(\alpha)=\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>\alpha\}|}{|E|},\qquad
 \Phi_\B(t)=\begin{cases}t,&0\le t\le1,\\ C_\B(1/t),&t>1.\end{cases}
\]
We call $\{f:\int_{\R^k}\Phi_\B(|f|)<\infty\}$ the native class. A counterexample requires a density basis and a function in this very class for which differentiation fails on a set of positive measure. A lower estimate on a maximal operator alone leaves open how large the native integrability requirement may be.

\subsection*{Why equal exponents matter}
Berezhnoi and Novikov \cite{berezhnoi} studied separation of differentiation classes on a fixed domain. Goel \cite{goel} claims counterexamples with power halos under full homothecy invariance. The dimensional lifting theorem in the companion paper \cite[Theorem~6.2]{sun} shows that taking a product with the ordinary cube basis preserves the halo growth $\Phi(t)\asymp t^p$ for $p>1$ and preserves the validity or failure of differentiation in the native class.

Here we take products of one-dimensional bases with the same critical exponent $p$. For the bases constructed below, each additional factor contributes $(1+\log t)^p$ to the growth of the halo. Already for two factors, iterating the indicator estimate introduces the integral $\int_{\alpha/2}^1 ds/s$. Raising the resulting bound to the $p$th power gives a candidate halo of order $t^p(1+\log t)^p$. A witness known only to belong to $L^p$ may fail this stronger integrability test.

Two different counts of band products resolve the issue. Fixing the sum of $k$ band indices at a level comparable to $N$ gives order $N^{k-1}$ choices and determines the sharp halo lower bound. Allowing each index to range independently over an interval of length comparable to $N$ gives order $N^k$ contributions to a function average. After including the logarithmic factor in the modular, the cost per unit observation volume is $O(N^{1-p})$. Its decay permits averages to diverge on a set of full measure in the cube.

\begin{theorem}\label{main}
Let $k\ge1$ be an integer and $2<p<\infty$. Set $Q=(0,1)^k$ and $\beta=p(k-1)$. There exists a homothecy-invariant Busemann--Feller density basis $\B$ in $\R^k$ consisting of finite unions of bounded open axis-parallel boxes whose indicator halo satisfies
\[
 \Phi_\B(t)\asymp_{p,k} t^p(1+\log t)^\beta\qquad(t>1).
\]
There exists a nonnegative compactly supported measurable function $f$ on $\R^k$ such that
\[
 \int_{\R^k} f(x)^p(1+\log^+ f(x))^\beta\,dx<\infty,
 \qquad \int_{\R^k}\Phi_\B(f(x))\,dx<\infty,
\]
yet
\[
 \limsup_{\substack{x\in R\in\B\\\diam R\to0}}
 \frac{1}{|R|}\int_R f(y)\,dy=\infty
 \qquad\text{for almost every }x\in Q.
\]
\end{theorem}

\begin{remark}[Extension to $1<p\le2$]
The same conclusions hold for $1<p\le2$ if one assumes the restricted weak-type estimate for the one-dimensional templates in \cite[Proposition 8.2]{goel}. Remark~\ref{lineapp} explains the input to Theorem~\ref{product}. The proof of Theorem~\ref{main} for $p>2$ does not use this estimate.
\end{remark}

For $k=1$ the halo is comparable to $t^p$. For $k\ge2$ it is inequivalent to every power. Sections~\ref{transfer}--\ref{activation} prove the transfer theorem. Sections~\ref{masks}--\ref{second} give a separate proof of the geometric input for $p>2$. We acknowledge the influence of \cite{goel} on the use of bands, refining grids, parameter trees and local averaging. Our second construction uses a different probability law, puts the omitted tests at the end of each path, and works with one band at a time in $L^2$. No estimate from that preprint is used in the second proof. The two approaches share a multiscale strategy. Section~\ref{category} gives a nonconstructive argument using the finite estimates.

\section{Critical products}\label{transfer}
Put $q=p/(p-1)$, $b>1$. We use the following conditions on finite unions of open intervals $G_m\subset(0,1)$, $m\ge1$.
\begin{enumerate}
\item[(H)] The family $\A$ of all $u+LG_m$, $L>0$, satisfies
$|\{M_\A\ind_E>\alpha\}|\le C\alpha^{-p}|E|$ for $0<\alpha<1$.
\item[(B)] There are disjoint intervals $I_a\subset(0,1)$, $0\le a<m$, on which $y\asymp b^{-qa}$, with
\[
 |G_m\cap I_a|/|G_m|\ge c b^{-(q-1)a}.
\]
There is $z_m\in G_m$ with $z_m\ge c_0>0$. All constants are uniform in $m,a$.
\end{enumerate}
The intervals may depend on $m$. For infinite $S_i\subset\N$, let $\B_{\mathbf S}$ consist of all products of $k$ independently translated and dilated templates with $m_i\in S_i$.

\begin{proposition}[A sufficient band-mass condition]\label{goelapp}
Fix $1<p<\infty$, $q=p/(p-1)$, $t_a=2^{-\lceil aq\rceil}$ and $\tau_m=2^{-m}$. Suppose that $G_m\subset(0,1)$ are finite unions of open intervals and, for some $C>0$, every $m\ge1$ and $0\le a<m$ satisfy
\[
 |G_m|\le C\tau_m,\qquad
 |G_m\cap(t_{a+1},t_a)|\ge
 \tau_m2^a(t_a-t_{a+1})-\tau_m^q/16 .
\]
Then $|G_m\cap(t_{a+1},t_a)|/|G_m|\ge (8C)^{-1}2^{-(q-1)a}$.
Every point $y$ of this band satisfies $2^{-q-1}2^{-qa}\le y\le 2^{-qa}$, and each $G_m$ contains a point at least $2^{-q-1}$.
\end{proposition}
\begin{proof}
Since $t_{a+1}\le t_a/2$ and $t_a\ge 2^{-qa-1}$, the main term is at least $\tau_m2^{-(q-1)a}/4\ge\tau_m^q/4$. After the subtraction at least half this lower bound remains. Divide by $C\tau_m$ and use the band with $a=0$ for the last assertion. The location bounds follow from the definition of $t_a$.
\end{proof}

\begin{remark}[Application to the line templates]\label{lineapp}
In \cite[Sections 2, 8 and 9]{goel} the fraction retained on $(t_{a+1},t_a)$ before any trimming is $\tau_m2^a$. The volume bound and the loss allowed in (19) there give the hypotheses of Proposition~\ref{goelapp} with $C=p+1$. This verifies (B) with $b=2$. The separate input for (H) is \cite[Proposition 8.2]{goel}. No lower halo or divergence assertion from that paper is needed.
\end{remark}

\begin{theorem}[Critical products]\label{product}
Let $k\ge1$ be an integer, $1<p<\infty$, $q=p/(p-1)$, $b>1$ and $\beta=p(k-1)$. Let $G_m\subset(0,1)$, $m\ge1$, be nonempty finite unions of open intervals. Suppose the maximal operator $M_\A$ over all translates and positive dilates of these sets satisfies
\[
 |\{M_\A\ind_E>\alpha\}|\le C\alpha^{-p}|E|
 \quad(0<\alpha<1,\ 0<|E|<\infty).
\]
Suppose also that for each $m$ there are disjoint intervals $I_{m,a}\subset(0,1)$, $0\le a<m$, with
\[
 y\asymp b^{-qa}\quad(y\in I_{m,a}),\qquad
 |G_m\cap I_{m,a}|\ge c b^{-(q-1)a}|G_m|
\]
uniformly in $m,a$. For any infinite $S_i\subset\N$, $1\le i\le k$, let $\B_{\mathbf S}$ consist of all $\prod_i(u_i+L_iG_{m_i})$ with $u_i\in\R$, $L_i>0$ and $m_i\in S_i$. With unrestricted observation these are homothecy-invariant density bases with
\[
 \Phi_{\B_{\mathbf S}}(t)\asymp t^p(1+\log t)^\beta\quad(t>1)
\]
uniformly in $\mathbf S$. There exists a single nonnegative compactly supported $f$ on $\R^k$ with $\int_{\R^k} f^p(1+\log^+ f)^\beta<\infty$ whose upper shrinking averages are infinite on a common set of full measure in $(0,1)^k$ for all these bases.
\end{theorem}
\begin{proof}[Proof of the halo estimates]
The band with $a=0$ provides $z_m\in G_m$ with $z_m\ge c_0>0$. Write $Q=(0,1)^k$. Let $M_i$ act in the $i$th variable. By Fubini it satisfies (H) on the product space. Integrating the distribution estimate over a set $U$ of finite measure gives
$\int_U M_i\ind_E\lesssim |U|^{1-1/p}|E|^{1/p}$. Layer cake and sublinearity therefore give
\[
 \|M_i h\|_{p,\infty}\lesssim \int_0^\infty|\{|h|>s\}|^{1/p}\,ds .
\]
One can use rational translations and dilations throughout by openness and continuity of the integrals under change of parameters. This also ensures measurability of the iterates.

The product maximal operator is dominated by $M_1\cdots M_k$. If the last $j$ iterates on $\ind_E$ give $h$ with distribution bounded by $C|E|s^{-p}(1+\log(1/s))^{p(j-1)}$ for $0<s<1$, then $0\le h\le1$. Discarding the part at most $\alpha/2$ costs at most $\alpha/2$ in the next maximal function. The layer integral of the remainder is bounded by
\[
 C|E|^{1/p}\left[(1+\log(2/\alpha))^{j-1}
 +\int_{\alpha/2}^1(1+\log(1/s))^{j-1}\frac{ds}s\right].
\]
This proves the upper estimate by induction from (H). Approximate each bounded measurable set in measure by finite unions of boxes. Off their boundaries their indicators are locally constant, and the upper estimate applied to the symmetric difference gives differentiation on letting the error tend to zero. Local truncation handles unbounded sets.

Write $P(y)=\prod_i y_i$, $d=c_0/2$, and for large integers $N$ put
\[
 E_N=\{y\in Q:P(y)<b^{-2N}\},\qquad
 D_N=\{x\in(0,d)^k:b^{-N-1}<P(x)<b^{-N}\}.
\]
Substitution $u_i=-\log y_i$ gives
$|\{y\in Q:P(y)<e^{-s}\}|=\int_s^\infty e^{-v}v^{k-1}\,dv/(k-1)!$.
Scaling by $d$ in the second set yields
\begin{equation}\label{vol}
 |E_N|\asymp b^{-2N}N^{k-1},\qquad |D_N|\asymp b^{-N}N^{k-1}.
\end{equation}
For each $x\in D_N$ choose any $m_i\in S_i$ larger than $2N+C$ and use
$R_x=\prod_i(x_i/z_{m_i})G_{m_i}\subset Q$. On a product of the corresponding scaled bands, with $|\mathbf a|=\sum_i a_i$,
\begin{equation}\label{bands}
 P(y)\asymp b^{-N-q|\mathbf a|},\qquad
 \frac{|\text{band product inside }R_x|}{|R_x|}
 \ge c^k b^{-(q-1)|\mathbf a|}.
\end{equation}
For $|\mathbf a|=\lceil(N+C)/q\rceil$ with $C$ sufficiently large, these pieces lie in $E_N$. There are $\asymp N^{k-1}$ such compositions. Thus the average exceeds $\alpha_N=c' N^{k-1}b^{-N/p}$ for small fixed $c'>0$. By \eqref{vol},
\[
 \Phi_{\B_{\mathbf S}}(1/\alpha_N)\gtrsim b^N
 \asymp \alpha_N^{-p}(1+\log(1/\alpha_N))^\beta .
\]
The reciprocals eventually increase with bounded successive ratios, proving the lower estimate by monotonicity. For bounded $t>1$ use $\Phi(t)\ge1$.
\end{proof}

\section{Activation and a common witness}\label{activation}
Let $\Psi(t)=t^p(1+\log^+t)^\beta$, with $\Psi(0)=0$. This increasing convex function satisfies $\Psi(At)\le A^p(1+\log A)^\beta\Psi(t)$ for $A\ge1$.

\begin{lemma}\label{cost}
There are bounded nonnegative functions $g_N$ on $Q$ with
\[
 \int_Q\Psi(g_N)\lesssim |D_N|N^{1-p},
 \qquad \av_{R_x}g_N>1\quad(x\in D_N)
\]
for every choice of indices as in \eqref{bands}.
\end{lemma}
\begin{proof}
Use a sufficiently large constant multiple of
\[
 N^{-k} b^{-N/p}P(y)^{-1/p}\ind_{\{b^{-4N}<P(y)<1\}}.
\]
The logarithmic factor in $\Psi$ costs at most $C N^\beta$. Since
$\int_{Q\cap\{P>b^{-4N}\}}dy/P(y)=(4N\log b)^k/k!$, the integral is at most
$C b^{-N}N^{-kp+\beta+k}=C b^{-N}N^{k-p}$.
For $0\le a_i\le\lfloor N/(kq)\rfloor$ the pieces in \eqref{bands} lie inside the cutoff for large $N$. Each contributes at least a constant times
$N^{-k} b^{(q/p-q+1)|\mathbf a|}=N^{-k}$ to the average before multiplication. There are $\asymp N^k$ disjoint pieces.
\end{proof}

\begin{lemma}\label{amp}
For every $A\ge1$, $\eta,\delta,\eps>0$ there exists a bounded $h\ge0$ supported in $K=[-1,2]^k$ with $\int\Psi(h)<\eta$. On a common subset of $Q$ of measure greater than $1-\eps$, every $\B_{\mathbf S}$ admits at each point a region of diameter less than $\delta$ with average of $h$ greater than $A$.
\end{lemma}
\begin{proof}
Take $0<\eps<1$. For $L=\lceil 2^k|D_N|^{-1}\log(2/\eps)\rceil$ independent translations uniform in $(-1,1)^k$, the expected uncovered measure in $Q$ is at most $(1-2^{-k}|D_N|)^L\le\eps/2$. Fix translations leaving less than $\eps$ uncovered. The maximum of the corresponding translates of $Ag_N$, extended by zero, costs at most
\[
 C(1+\log(2/\eps)) A^p(1+\log A)^\beta N^{1-p}.
\]
Choose $N$ so this is less than $\eta$. All witnessing sets are in translates of $Q$. Copy the entire function by homotheties onto the grid of subcubes of side $1/J$ in $Q$ and take their maximum, keeping the parts outside the subcubes. The supports stay in $K$, the cost is bounded by $J^kJ^{-k}\eta$, and the diameters are at most $\sqrt k/J$. Choose $J>\sqrt k/\delta$. The same covered set works for all subselections because Lemma~\ref{cost} is uniform in the template indices.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{product}]
Use Lemma~\ref{amp} with $A=2^j$ and $\eta=\eps=\delta=2^{-j}$, $j\ge1$. The supremum of the resulting functions has modular at most $\sum_j2^{-j}$. Almost every point misses only finitely many of the common covered sets by summability. The shrinking averages thus have infinite upper limit simultaneously for all $\mathbf S$. At values below one the native modular is integrable by bounded support.
\end{proof}

\section{A second realization by paired masks}\label{masks}
We now prove (H) and (B) from scratch for $p>2$. Set
$\theta=3/4$, $b=\theta^{-1}$, so $1<q<2$.
Choose rational $t_0=1,t_1,\ldots$ within relative error $1/100$ of $b^{-qa}$ at index $a$, so $t_a\asymp b^{-qa}$ and successive ratios bounded away from zero and one. In template $m$ let $I_a=(t_{a+1},t_a)$ for $a<m$, $I_m=(0,t_m)$. Put $w_a=b^{-qa}$ and $B_a=b^a$. The endpoint errors give, for $a<m$,
\[
 0.2325 w_a\le (0.99-1.01/b)w_a\le |I_a|\le1.01w_a,\qquad
 y\ge0.99 b^{-2}w_a\quad(y\in I_a).
\]
The terminal interval has length $t_m\asymp w_m$. The final geometric estimates may depend on $p$ but are uniform in $m$, the subdivisions, the scales and the number of copies. In contrast, probabilities of failure at a single stage will be estimated with all previous meshes fixed.

Start with a mesh $\rho_0$ dividing all endpoints of this template, smaller than $w_m/1000$. Meshes $\rho_j$, $1\le j\le m$, are obtained by subdividing each preceding cell into an even number of equal children. We choose this number as large as necessary, in lexicographic order of $(m,j)$. On successive pairs of children within each parent place independent binary words with law
\[
 \Pr(11)=1/2,\qquad \Pr(10)=\Pr(01)=1/4.
\]
Use fresh words at every level, including below previously rejected cells. Let $X_j$ be the resulting mask. On band $a$ apply only the first $d_a=m-a$ masks. Define
\[
 F_{a,j}=B_a\ind_{I_a}\prod_{i=1}^j(b X_i)
 \quad(0\le j\le d_a),\qquad F_a=F_{a,d_a}.
\]
Take $G_m$ to be the union of the interiors of the surviving cells on each band. Up to endpoints $\sum_a F_a=b^m\ind_{G_m}$. Superscripts $T$ denote composition with $T^{-1}$, where $T(y)=u+Ly$, $L>0$. Template indices are implicit in $T$.

Unlike the initial skipped tests in \cite[(3)]{goel}, the terminal omissions here allow an entire branch of the parameter tree to be shortened once its band is known. The two bits of a pair have negative covariance. They provide both a lower bound on the number retained and a lower variance bound for weighted sums, even if many maps use a common bit.

We require on every parent at level $j-1$ a retained fraction within $\theta(1\pm 2^{-j-4})$. The independent counts of retained children in a pair have mean $3/2$ and lie in $[1,2]$. The number of parents is fixed before the subdivision, so concentration and a finite union bound give the requirement with probability tending to one as $\rho_j\downarrow0$. Since the products of $1\pm2^{-j-4}$ are bounded above and away from zero uniformly over all partial ranges, multiplication gives, on any surviving level-$j$ cell $J$ in the band, for $j\le i\le d_a$,
\begin{equation}\label{balance}
 \int_J F_{a,i}\asymp B_a b^j |J|,\qquad
 \int F_{a,i}\asymp B_aw_a .
\end{equation}
The second assertion follows by summing over level-zero cells. Summing over bands gives
\[
 b^m|G_m|\asymp\sum_{a=0}^m b^{-(q-1)a}\asymp_p1,
 \qquad \frac{|G_m\cap I_a|}{|G_m|}\gtrsim_p b^{-(q-1)a}.
\]
The first band supplies an anchor bounded away from zero. This proves (B). Every pair has a retained child, a separate fact needed for short intervals.

Two further requirements will be imposed at each subdivision. The first controls a union of many almost coincident copies. The second concerns only two copies. Both have conditional probability tending to one given the preceding masks.

\section{Union control in parameter space}\label{tree}
Group maps of a fixed template into blocks $P$ by $D\le L<2D$, $u\in D[n,n+1)$, with $D$ dyadic and $n\in\mathbb Z$. Translate and divide by $D$ so parameters lie in $[0,1)\times[1,2)$ and outputs in $[0,3]$. For a finite nonempty selection in a block partition the parameter square at depths $j=1,\ldots,m$ by nested square grids of side $\lambda\rho_j$, where $\lambda$ is a small reciprocal integer depending only on $m$ and the fixed band constants. Keep occupied nodes. For a probability $\mu$ on the selected maps let $\mu(v)$ denote its mass in node $v$. Put
\[
 \mathcal E(\mu)=\sum_{j=0}^m b^j\sum_{|v|=j}\mu(v)^2,\qquad
 \kappa=(\min_\mu\mathcal E(\mu))^{-1}.
\]
Depth zero consists of the root. In particular $c b^{-m}\le\kappa\le1$.

\begin{lemma}\label{union}
The meshes and masks can be chosen so that for every such selection
\[
 \left|\bigcup_{T\in P}TG_m\right|\le C D\kappa .
\]
\end{lemma}
\begin{proof}
We give details of the simultaneous choice. Use the same energy rooted at each node, with depth reset to zero, and denote its reciprocal minimum by $c_v$. A leaf has $c_v=1$. If the child masses are $x_i$ with $\sum_i x_i=1$, the least energy for this split is $1+b\sum_i x_i^2/c_i$. Minimizing over the split gives
\begin{equation}\label{split}
 c_v=\frac{s_v}{1+s_v},\qquad s_v=\theta\sum_{u\in\ch(v)}c_u .
\end{equation}
Stop at the first nodes with $c_v\ge1/2$. A single path gives $c_v\ge b^{-m}/4$, so each unstopped vertex has fewer than $4b^m/\theta$ children. The shortened tree has at most $K_m=\lceil(10+10 b^m)^{m+1}\rceil$ nodes independently of the meshes. A stopped vertex of mass $x$ and depth $d$ contributes $b^d x^2$ to the shortened energy. The optimal continuation including that vertex costs $b^d x^2/c_v\le2b^d x^2$. Consequently the shortened capacity is at most $2\kappa$. More generally, restoring at most $a$ omitted edges along a single path below each new leaf costs at most $\sum_{i=0}^a b^i\le4b^a$ times the contribution of that leaf. Thus shortening by at most $a$ levels raises capacity by a factor at most $4b^a$. If the root stops, the enclosing interval gives the result.

\smallskip\noindent\emph{Survival estimate.} On any finite tree give leaves value $g=1$ and other nodes value
\[
 g_v=\theta\sum_{u\in\ch(v)}g_u/(1+g_u).
\]
For this same tree put $u_v=g_v/(1+g_v)$. At a leaf $u_v=1/2\le1=c_v$. At an internal node,
\[
 u_v=\frac{\theta\sum_i u_i}{1+\theta\sum_i u_i}
 \le\frac{\theta\sum_i c_i}{1+\theta\sum_i c_i}=c_v .
\]
This proves $\min(1,g_v)\le2c_v$ by induction.

For a frontier of living vertices put $X=\sum_v g_v$. Upon testing the children of living nonterminal vertices with one fresh level of masks, let $Y$ be the sum of the surviving child values; a surviving terminal vertex signifies success. With
$\psi(x)=1-(1-x/h)_+^2$ for a sufficiently small absolute $h>0$,
\begin{equation}\label{super}
 \mathbb E\psi(Y)\le\psi(X)
\end{equation}
when no living vertex is terminal. The inequality remains valid for repeated tests of the same bit and for tests of opposite bits in one pair.

Condition on the past and fix the tree and the observation point. Only $X<h=10^{-6}$ needs proof. Writing $r_i$ for the child values, we have $r_i\le h/(\theta-h)<1$ and
\[
 X=\theta\sum_i\frac{r_i}{1+r_i},\qquad
 \Delta=\mathbb EY-X=\theta\sum_i\frac{r_i^2}{1+r_i}\le X.
\]
Group all tests using the same pair into nonnegative total weights $A,B$ on its two bits. The covariance matrix has diagonal $3/16$ and off-diagonal $-1/16$, with eigenvalues $1/8,1/4$. For $Z=Y-\mathbb EY$ and $\sigma^2=\mathbb E Z^2$ this implies
\[
 \sigma^2\ge\tfrac18\sum(A^2+B^2)\ge\tfrac18\sum_i r_i^2,\qquad
 \Delta\le6\sigma^2 .
\]
Each independent centered pair contribution $Z_e$ of variance $v_e$ satisfies $|Z_e|^2\le(A+B)^2\le16v_e$. Multiplying by $Z_e^2$ and taking expectations yields
\[
 \mathbb E Z^4\le16\sum_e v_e^2+6\sum_{e<f}v_ev_f\le19\sigma^4.
\]
Interpolation gives $\|Z\|_2^3\le\|Z\|_1\|Z\|_4^2$, so $\mathbb E|Z|\ge\sigma/\sqrt{19}$. Since $\mathbb E Z_-=\mathbb E|Z|/2$, it follows that $\mathbb E Z_-^2\ge\sigma^2/76$. For $u=h-X$ one has $(u-Z)_+^2\ge u^2-2uZ+Z_-^2$. Replacing $u-Z=h-Y+\Delta$ by $h-Y$ loses at most $2(h+\Delta)\Delta\le24h\sigma^2$. Hence
\[
 \mathbb E(h-Y)_+^2\ge(h-X)^2+(1/76-24h)\sigma^2\ge(h-X)^2,
\]
which is \eqref{super}. Once a terminal vertex survives, the potential stays one.

\smallskip\noindent\emph{Passage to copies.} For each nonroot node use the lower corner of its parameter square as representative. On $[0,3]$ its inverse differs from every descendant inverse by at most $4\lambda\rho_j$ at depth $j$. Exclude strips within $5\lambda\rho_j$ of grid boundaries in representative inverse coordinates, including 0 and 1. Total excluded length is at most $40 K_m\lambda$, since each grid has at most $2/\rho_j$ boundaries and each strip has length at most $20\lambda\rho_j$. Fix $\lambda$ before the subdivisions so that $100K_m\lambda\le b^{-m}$. Outside the strips every first child determines one band for its descendants, or lies outside the prototype interval. In the latter case discard it. In band $a$ truncate that branch at depth $m-a$ or its earlier stopping vertices. A point in a selected output must have a surviving path in this relaxed tree. For $a=m$ count immediate success without a test.

For clarity, the initial potential can depend on the observation coordinate $z$. If $c_i'$ is the capacity of the shortened subtree at first child $i$ before band truncation, the new subtree capacity is at most $4 b^a c_i'$. By the recursion for $g$, the initial potential is bounded by $C_h\sum_i b^{a_i(z)}c_i'$ over valid children, including immediate success since $c_i'\gtrsim b^{-m}$. Each weight integrates to at most $2\sum_a b^a|I_a|\lesssim1$. Also if $\kappa<1/4$, the shortened root capacity is at most $2\kappa<1/2$, so \eqref{split} yields $\sum_i c_i'\le4\kappa/\theta$. For $\kappa\ge1/4$ the lemma is trivial. Thus the initial integral is $O(\kappa)$.

\smallskip\noindent\emph{Uniformity.} For a fixed abstract tree and observation coordinate $z$, let $V_0(z)$ be the initial potential just described. Set $V_j(z)=1$ if a leaf has been reached by time $j$, and otherwise set $V_j(z)=\psi(\sum_{v}g_v)$ over the living depth-$j$ nodes, using zero for an empty sum. The values $g_v$ always refer to the tree truncated according to $z$, before any bits are tested. A node is living when every representative test on its path has passed. For the root with no valid children use zero. In particular $V_m$ indicates relaxed success. We need a deterministic bound on $\int V_m$ for a tree chosen after seeing all the masks.

 At stage $j$ require that the integral over $[0,3]$ of the potential after the test is at most its integral before the test plus $b^{-m}/m$. Compute these potentials everywhere by the representative rule, without excluding strips, declaring a test outside $(0,1)$ unsuccessful. This last convention can only decrease the next potential relative to testing an arbitrary in-range bit, since $\psi$ is increasing. For fixed representative data through depth $j$ and a fixed abstract shortened tree, all truncations and future $g$ values are determined by the first representatives and the tree shape. No future coordinates are needed. Conditional expectation satisfies \eqref{super} pointwise. Changing one pair changes this integral by at most $4K_m\rho_j$ because only the inverse images of its two cells under the current representatives matter. There are $1/(2\rho_j)$ independent pairs. The sum of squared sensitivities is at most $8K_m^2\rho_j$, so the bounded differences inequality gives failure probability at most
\[
 \exp\left(-\frac{b^{-2m}}{4m^2 K_m^2\rho_j}\right).
\] The number of tests is at most $C_{m,\lambda}\rho_j^{-2K_m}$, counting all abstract trees and all grid representatives through this level. The union bound tends to zero. These one-step inequalities hold for every permissible prefix. Thus, even if the final tree is selected adaptively, one can use its own prefix in each already imposed inequality. Telescoping and using $\kappa\ge b^{-m}/4$ gives
\[
 D^{-1}\left|\bigcup_{T\in P}TG_m\right|
 \le b^{-m}+\int_0^3 V_m(z)\,dz
 \le 2b^{-m}+\int_0^3 V_0(z)\,dz\lesssim\kappa .
\]
\end{proof}

\section{Two-copy estimates and localization}\label{pairs}
In this section all meshes carry the index of their own template. In particular a stage of an earlier template precedes every stage of a later one, irrespective of their physical scales. At a stage $(m,j)$ set $\sigma=\rho_{j-1}$, $\rho=\rho_j$. In an integral of a product of two transformed band densities call a factor at this stage active. All inactive factors must be from strictly earlier stages or from the unmasked bands of the present template. Normalize by the largest active map, so this map is the identity. If both factors are active write the other map as $v+sy$, and require
\begin{equation}\label{separation}
 \sigma/4\le s\le1,\qquad |v|+|1-s|\ge\lambda\sigma/8.
\end{equation}
Here $\lambda$ is the parameter mesh constant for $m$. With one active factor there is no separation or scale restriction on the other.

\begin{lemma}\label{pair}
Uniformly in these maps, replacing every active $F_{a,j}$ by $F_{a,j-1}$ changes the integral of the product by at most $\epsilon_{m,j} L_*$, where $L_*$ is the largest active scale before normalization and 
\[
 \epsilon_{m,j}=\frac{2^{-m-10}}m w_m^2\rho_{j-1},\qquad
 \bar\epsilon_m=\frac{2^{-m-10}}m w_m^2\rho_0\ge\epsilon_{m,j}.
\]
The second quantity will be used only when the error can be measured on the active scale itself. This requirement is compatible with Lemma~\ref{union} and \eqref{balance}.
\end{lemma}
\begin{proof}
The tolerance is fixed once the preceding meshes have been chosen. In particular it is positive and independent of the new subdivision count. All concentration constants below may depend on the stage and preceding meshes. In normalized coordinates we integrate on $(0,1)$. One active factor has exactly its preceding conditional mean. With two active factors, dependence requires that both inverse coordinates use the same pair, hence $|(s-1)x+v|\le2s\rho$. If the exceptional set is nonempty then $|v|\le |1-s|+2\rho$, so for $\rho\le\lambda\sigma/32$ condition \eqref{separation} implies $|1-s|\ge\lambda\sigma/32$. The exceptional length is at most $128\rho/(\lambda\sigma)$. Since both heights are at most $b^m$, the bias tends uniformly to zero and can be made at most $\epsilon_{m,j}/4$.

Changing one pair affects the integral by at most $4b^{2m}\rho$. The sum of squared sensitivities is at most $8b^{4m}\rho$. Thus deviations from the conditional mean exceeding $\epsilon_{m,j}/2$ have probability at most $2\exp(-\epsilon_{m,j}^2/(16b^{4m}\rho))$.

For two active maps intersecting in their enclosing intervals one has $|v|\le1$. Partition $(v,s)$ into squares of side $\rho^2$ and take one admissible representative per occupied square. Moving between such maps changes the integral and the preceding integral by $O_m(\rho)$, since $O(1/\rho)$ endpoints move by at most $2\rho^2$. For one active map the other function on $(0,1)$ has a bounded number of pieces fixed before the current mesh is chosen. Round all clipped endpoints in order to a grid of step at most $\rho^2$, keeping the heights from the finite set fixed by the past. This also covers arbitrarily large scale ratios. This finite list is polynomial in $1/\rho$ for the current stage, and the integral error tends to zero. The expectation argument works for the rounded functions as well. Choose $\rho$ so the combined rounding error in both integrals is at most $\epsilon_{m,j}/4$. Together with the bias and deviation allowances this gives the stated tolerance. In both cases the number of tests is at most $C\rho^{-C'}$, with constants fixed before choosing $\rho$. Thus the failure probability is at most $2C\rho^{-C'}\exp(-c_m/\rho)$ for all sufficiently small admissible meshes. A union bound proves the claim simultaneously with the earlier requirements. Each later stage preserves every earlier test because these tests involve partial densities and abstract tree shapes only.
\end{proof}

\begin{remark}[Deterministic specification]\label{algorithm}
For an entirely rational instance take $t_a=(2/3)^a$, $q=\log(3/2)/\log(4/3)$ and $p=q/(q-1)>2$. Use an initial mesh dividing the endpoints and smaller than $w_m/1000$, and take $\lambda$ a reciprocal integer with $100 K_m\lambda\le b^{-m}$ (one may take $K_m=\lceil(10+10 b^m)^{m+1}\rceil$). At each step enumerate even subdivision counts in increasing order and words in lexicographic order. Accept the first choice satisfying the balance tests, the finite integrated potential inequalities and Lemma~\ref{pair}. The latter tests can be made directly: with one active map its integral against a fixed earlier step function transformed by $v+sy$ is piecewise affine in $(v,s)$, by ordering the endpoints against the fixed active endpoints. The same applies with two active maps. The constraints are finite unions of rational polyhedra, so checking a violation is rational linear feasibility, including for unbounded parameters. The potential integrals use rational step functions and rational tree recursions. Zero-probability words are excluded. The probability estimates prove termination at each stage for every accepted past. In particular there is no need to decide a statement about all future templates in this search. This prescription prioritizes verifiability over efficiency.
\end{remark}

Fix a band $a$ and abbreviate $B=B_a$, $w=w_a$. For two maps $T,S$ with scales $L\ge l$ write $r=wl$. Let $J_S$ be the interval centered at the midpoint of $S I_a$ of length $20r$. Constants below are uniform over templates containing the band. We use $F^T,F^S$ for their final transformed band densities.

\begin{lemma}[Separated blocks]\label{far}
If the templates differ or $L/l\ge2$, then
\[
 \int F^T F^S\lesssim B r\,\av_{J_S} F^T .
\]
\end{lemma}
\begin{proof}
If the template of $S$ is later, reduce all its levels by Lemma~\ref{pair}, keeping $T$ fixed. The new integral is at most $B\int_{S I_a}F^T$ and the total error is at most $m_S\bar\epsilon_{m_S} l\le w_{m_S}l\le r$. If the original integral is positive, a surviving final cell of $T$ meets $S I_a$. To absorb the error when this cell is small, we use the following observation, also needed below.

If the original integral is positive, choose $y\in S I_a$ in a surviving cell of $T$ away from endpoints. Since $|S I_a|\le1.01r$, the entire interval $(y-r,y+r)$ lies in $J_S$. Let $i$ be the first applied level of $T$ with $\rho_i L<r/128$, or the final level if no crossing occurs. For a crossing at $i=1$ regard the whole band as the parent. It is partitioned into complete pairs because every level-zero cell has an even number of children. Then
\begin{equation}\label{local}
 \av_{J_S} F^T\gtrsim B b^i .
\end{equation}
Indeed, with no crossing a surviving final cell has length at least $r/128$ (or the unmasked band has length $\gtrsim r$). Its part within distance $r$ of $y$ suffices. At a crossing the surviving parent has length at least $r/128$, with the same assertion for the initial band since $|I_a|\ge w/128$ for the indicated choices of endpoints. If its length is at most $r$, use \eqref{balance} on the whole parent, summing the level-zero cells in the initial case. Otherwise a segment of length $r/2$ inside the parent within distance $r$ of $y$ loses at most $4\rho_iL$ to incomplete pairs at its ends. The complete pairs occupy at least $r/4$. Every pair has a survivor, and \eqref{balance} applies to its descendants. The factor $b$ between parent and child is fixed. This proves \eqref{local}. Since $B\ge1$, \eqref{local} absorbs an additive error of size $r$ into $CBr\,\av_{J_S} F^T$. This finishes the case of a later $S$. If the original integral vanishes the lemma is automatic.

When $T$ is later, reduce its levels strictly above $i$, leaving $S$ fixed. If any levels are removed, $i$ is a crossing and for every removed $j$ we have $\rho_{j-1}L\le\rho_i L<r/128$. Thus the total error on the larger scale is bounded by
\[
 L\sum_{j=i+1}^{d_a}\epsilon_{m_T,j}
 =\frac{2^{-m_T-10}w_{m_T}^2}{m_T}
 \sum_{j=i+1}^{d_a} L\rho_{j-1}
 \le \frac{2^{-m_T-10}w_{m_T}^2}{128}\,r\le r.
\]
An empty sum is zero. The parent mesh in the tolerance is essential since $L/l$ may be arbitrarily large. The remaining factor is bounded by $B b^i$, and $\int F^S\lesssim B r$ by \eqref{balance}. Now use \eqref{local}.

For equal templates with $L/l\ge2$, reduce the two factors together down to $i$. At every removed level $l/L>128\rho_{j-1}/w$ and $1-l/L\ge1/2$, so \eqref{separation} holds. The same sum with $L_*=L$ bounds the error, since both active factors are reduced in a single application per level. The partially reduced smaller factor still has mass $\lesssim B r$. This completes the proof.
\end{proof}

\begin{lemma}[One block]\label{near}
For the minimizing probability $\mu$ of a block $P$ in Lemma~\ref{union},
\[
 \int\left(\sum_{T\in P}\mu(T)F^T\right)^2
 \lesssim D B^2 w/\kappa .
\]
\end{lemma}
\begin{proof}
For a pair in this block let $e$ be the largest depth $1\le e\le d_a$ at which their normalized parameter cells coincide or are neighbors (indices differ by at most one in each coordinate), or zero if none. Reduce both factors down to $\min(e+1,d_a)$. For every removed level $j$, non-neighboring cells at depth $j-1$ imply a parameter difference at least $\lambda\rho_{j-1}$ in block units. Normalizing the larger scale costs at most a factor two, so Lemma~\ref{pair} applies. The errors sum to at most $2m\bar\epsilon_m D\le 2wD$. The remaining integral is $\lesssim D B^2 w b^e$ by the height bound on one factor and \eqref{balance} on the other. At each depth the total probability of neighboring pairs is at most $9\sum_v\mu(v)^2$ by $2xy\le x^2+y^2$. For two independent draws from $\mu$, the event $e=j>0$ requires neighboring cells at depth $j$. Therefore
\[
 \mathbb E_\mu b^e\le1+9\sum_{j=1}^{d_a}b^j\sum_{|v|=j}\mu(v)^2\le9/\kappa .
\]
Averaging the pair integral proves the result.
\end{proof}

\section{Summing the second moments}\label{second}
Take any finite family of copies, with union $U$. Assign its points measurably and disjointly to covering blocks, giving sets $U_P$ and weights $W_P=|U_P|$. Discard zero weights. Lemma~\ref{union} gives $W_P\lesssim D_P\kappa_P$. For each block use its minimizing probability $\mu_P$ and write
\[
 H_a=\sum_{P:m_P\ge a} W_P\sum_{T\in P}\frac{\mu_P(T)}{L_T} F_a^T .
\]
All summands are nonnegative. We prove
\begin{equation}\label{moment}
 \|H_a\|_2^2\lesssim B_a^2 w_a |U|.
\end{equation}
For equal templates and equal or adjacent dyadic scale indices, blocks have only boundedly many interacting translation neighbors, since their enclosing intervals have length at most $3D_P$. The block weights and the two scale denominators contribute at most $W_P^2/D_P^2$ to each diagonal block term. Thus Cauchy--Schwarz and Lemma~\ref{near} bound these terms by
\[
 C B^2 w \sum_P W_P^2/(D_P\kappa_P)\lesssim B^2w |U|.
\]
For the other pairs order scales as $L_T\ge L_S$. In Lemma~\ref{far} the factor $r=wL_S$ cancels the smaller scale denominator $L_S$, leaving $w$. Sum first over $T$, enlarging to the whole nonnegative sum. The result, including a factor two for ordering, is bounded by
\[
 C B w\sum_P W_P\sum_{S\in P}\mu_P(S)\av_{J_S} H_a .
\]
Here the sum uses blocks containing band $a$. Each $x\in U_P$ lies within $3D_P$ of the center of $J_S$ for every $S\in P$, regardless of which copy covers $x$. Let $\mathcal M_w h(x)$ be the supremum of averages of $|h|$ on intervals $J$ with $x$ in the concentric dilate $(10/w)J$. This operator is bounded on $L^\infty$ with norm one and has weak $(1,1)$ constant $O(1/w)$ by comparison with the uncentered interval maximal operator. Splitting at half the threshold and integrating the weak estimate gives
\[
 \|\mathcal M_w h\|_2^2\lesssim w^{-1}
 \int_0^\infty\int_{\{|h|>t/2\}}|h|\,dx\,dt
 =2w^{-1}\|h\|_2^2 .
\]
Since $U_P$ are disjoint, the separated terms are at most
\[
 C B w\int_U\mathcal M_w H_a\lesssim B\sqrt{w|U|}\,\|H_a\|_2 .
\]
Writing $X=\|H_a\|_2$ gives $X^2\lesssim B^2w|U|+B\sqrt{w|U|}\,X$. Absorption proves \eqref{moment}. The square root of the aperture loss is essential here.

\begin{proof}[Proof of (H) and of Theorem~\ref{main}]
Suppose each selected copy has average of $\ind_E$ greater than $\alpha$. Since $\sum_a F_a=b^m\ind_{G_m}$ and $b^m|G_m|\asymp1$, summing over blocks gives
\[
 c\alpha |U|\le\sum_{a\ge0}\int_E H_a .
\]
By \eqref{balance}, $\|H_a\|_1\lesssim b^{-(q-1)a}|U|$. If $0<|E|<|U|$, choose $n\ge0$ with $b^{qn}\asymp |U|/|E|$. Using \eqref{moment} up to $n$ and the mass bound thereafter gives
\[
 \alpha |U|\lesssim
 \sqrt{|E||U|}\sum_{a=0}^n b^{(1-q/2)a}
 +|U|\sum_{a>n} b^{-(q-1)a}
 \lesssim |U|^{1-1/p}|E|^{1/p}.
\]
Indeed $q<2$ makes the first series geometric with increasing terms. The two bounds are respectively $C_p\sqrt{|E||U|}\,b^{n(1-q/2)}$ and $C_p|U|b^{-n(q-1)}$. Substituting $b^{qn}\asymp |U|/|E|$ and $(q-1)/q=1/p$ gives the claimed common order. For $|E|\ge|U|$ the conclusion is immediate. Taking the supremum over finite subunions of the open superlevel set proves (H). Condition (B) was proved in Section~\ref{masks}. Theorem~\ref{product} now applies. For $q=2$ this summation has an extra factor $n+1$, so this proof alone does not give that endpoint.
\end{proof}

\section{A nonconstructive disproof}\label{category}
We give a second existence argument. It uses finite tests and completeness, and does not construct a limiting witness. In particular the continuum of possible geometries is not used as a cardinality argument.

\begin{theorem}\label{baire}
Let $2<p<\infty$, $k\ge1$ be an integer, $Q=(0,1)^k$, $K=[-1,2]^k$ and $\Psi(t)=t^p(1+\log^+t)^{p(k-1)}$ for $t>0$, with $\Psi(0)=0$. There exists a sequence of finite unions of open intervals $G_m\subset(0,1)$ with the following property. For every fixed tuple of infinite sets $S_i\subset\N$, the family
\[
 \B=\left\{\prod_{i=1}^k(u_i+L_iG_{m_i}):u_i\in\R,\ L_i>0,\ m_i\in S_i\right\}
\]
is a homothecy-invariant Busemann--Feller density basis with $\Phi_\B(t)\asymp_{p,k}\Psi(t)$ for $t>1$. In the positive cone of $L^\Psi(K)$ with its Luxemburg norm, the set of functions $f$ whose zero extensions satisfy
\[
 \int_{\R^k}\Phi_\B(f)<\infty,\qquad
 \limsup_{\substack{x\in R\in\B\\\diam R\to0}}\av_R f=\infty
 \quad\text{for almost every }x\in Q
\]
is residual.
\end{theorem}
\begin{proof}
At the $r$th mask stage choose the next subdivision count large enough that conditional failure probability is below $2^{-r-2}$ for every admissible past. There are finitely many past words at each stage when the previous meshes are fixed. In particular $\epsilon_{m,j}$ is already fixed at this point and remains unchanged under every extension. The estimates in Sections~\ref{masks}--\ref{pairs} allow a common choice. Let $A_r$ denote the event of first failure at stage $r$. Conditioning on the preceding history gives $\Pr(A_r)\le2^{-r-2}$. The events are disjoint, so
\[
 \Pr(\text{all stages succeed})=1-\sum_{r\ge1}\Pr(A_r)
 \ge 1-\sum_{r\ge1}2^{-r-2}=\tfrac34 .
\] Fix any outcome with no failure. The preceding geometric proof gives (H) and (B) on this outcome.

Fix the subselection and extend functions by zero. The Luxemburg norm is
\[
 \|f\|_{\Psi,K}=\inf\left\{\lambda>0:\int_K\Psi(|f|/\lambda)\le1\right\}.
\]
For integers $j\ge2$ let $\mathcal O_j$ consist of $f\ge0$ for which
\[
 \left|\left\{x\in Q:\sup_{\substack{x\in R\in\B\\\diam R<1/j}}\av_R f>j\right\}\right|>1-2^{-j}.
\]
This condition is open in the cone. A finite subunion of qualifying regions suffices by measure regularity, and the finitely many strict inequalities persist by continuity of the averages on $L^\Psi(K)$, since the norm dominates the $L^p$ norm. For density, given $f\ge0$ and $0<r<1$, use Lemma~\ref{amp} with $A=j/r$, $\eta=1$, $\eps=2^{-j}$ and $\delta=1/j$. Then $f+rh\in\mathcal O_j$ and the perturbation has norm at most $r$. The positive cone is closed in the Banach space, hence complete. Baire's theorem and summability of $2^{-j}$ give the conclusion. The doubling bound for $\Psi$ implies finite modular at scale one for every member of the space. The upper halo estimate controls the native modular where $f>1$, while the remaining part is bounded by $|K|$. This argument applies to each fixed subselection. The common witness of Section~\ref{activation} is obtained separately, without intersecting uncountably many residual sets.
\end{proof}

One may alternatively take a compact space of word arrays on the fixed meshes. Each stage of the proof imposes a closed condition depending on finitely many words, including the simultaneous inequalities by the finite tests above. Every finite prefix of conditions is satisfiable by the first-failure bound. Compactness gives an array satisfying all of them. This formulation separates existence of the basis from the subsequent category argument for functions.

The category argument uses no particular infinite sequence of words or divergence function. Its geometric content is the simultaneous finite control just proved. Without such control, applying Baire's theorem to an unspecified nonempty collection of negative bases would be circular.

\begin{corollary}[Selection and finite exhaustion]
For every integer $k\ge1$ and $2<p<\infty$ there is a sequence of finite unions of open intervals $G_j\subset(0,1)$ with the following properties. Let $\B_{\mathbf S}$ consist of products of independent translates and positive dilates of $G_{j_i}$ with $j_i\in S_i\subset\N$.
\begin{enumerate}
\item In $(2^\N)^k$ with its product topology and independent fair Bernoulli measure, the selections for which $\B_{\mathbf S}$ is a density basis failing to differentiate its native class contain a dense $G_\delta$ of full measure.
\item If $S_i=\{1,\ldots,m\}$ for all $i$, the resulting basis differentiates its native class. As $m\to\infty$ its halo increases pointwise to the halo obtained with $S_i=\N$ for every $i$.
\end{enumerate}
\end{corollary}
\begin{proof}
Take the sequence given by Theorem~\ref{baire}. Infinite subsets form $\bigcap_n\bigcup_{j\ge n}\{S:j\in S\}$, a dense $G_\delta$ of full measure. Apply Theorem~\ref{product}. For a fixed finite truncation each prototype lies in its enclosing interval with bounded length ratio. Conversely an interval inside one fixed prototype can be mapped onto any prescribed interval, with the same fixed ratio of lengths of the resulting copy to the prescribed interval. Thus the product maximal operator is pointwise comparable, with truncation-dependent constants, to the strong maximal operator. The strong maximal theorem \cite{jmz} gives the upper estimate and differentiation in $L(\log L)^{k-1}$ locally. For the lower halo bound test $\ind_Q$ at points $x_i>1$ with $\prod x_i<c t$, using rectangles slightly larger than $\prod_i(0,x_i)$. Integration in logarithmic coordinates gives measure $\gtrsim t(\log t)^{k-1}$ for large $t$. Hence the finite native class is differentiated. Finally strict superlevel sets increase to the full ones for each test set, and the two suprema commute.
\end{proof}

\section{Scope}
The estimates used in the two routes can be summarized as follows.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Conclusion & Range & Input\\
\midrule
Product halo upper bound & $p>1$ & (H)\\
Product halo lower bound & $p>1$ & (B)\\
Common divergence witness & $p>1$ & (B) and halo upper bound\\
Line templates of \cite{goel} & $p>1$ & Remark~\ref{lineapp} (conditional)\\
Paired-mask realization & $p>2$ & Lemmas~\ref{union}--\ref{near} and \eqref{moment}\\
Residual divergence & $p>2$ & Paired masks and Lemma~\ref{amp}\\
\bottomrule
\end{tabular}
\end{center}

For a concrete non-power example in the plane, the rational construction of Remark~\ref{algorithm} gives
\[
 p=\frac{\log(3/2)}{\log(9/8)},\qquad
 \Phi(t)\asymp t^p(1+\log t)^p.
\]
The finite-search rule specifies the geometry without an oracle for maximal inequalities. The translations in Lemma~\ref{amp} may also be chosen by enumerating rational tuples: the uncovered measure is continuous in the translation parameters by $L^1$ translation continuity, and a strict margin is available. For the rational example, coverage can be certified from below by finite unions of rational boxes inside the open translated sets. No practical running time bound is intended.

The products permit disconnected prototypes. The proof gives no conclusion for convex bases or for halos of arbitrarily slow superlinear growth. It does not establish generic negativity among all invariant density bases. For $1<p\le2$ the application in Remark~\ref{lineapp} depends specifically on the uniform restricted estimate there. The independent argument for $p>2$ uses related geometric ideas and a different selection law. Its distinction is the reduction to two-copy bounds and an aperture estimate. A construction dispensing with parameter trees altogether remains of interest.

\section*{Acknowledgments}
The author conceived the research programme. AI tools were used to assist with mathematical deductions and manuscript preparation.

\end{document}